\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Leb}{\lambda}

\title{Oscillating slopes under a Stieltjes measure:\\ a counterexample}
\author{See Hai Ong}
\date{16/12/2026}

\begin{document}
\maketitle

\begin{abstract}
In 2011, George Lowther asked on MathOverflow~\cite{lowther2011} the following question. Let $f,g\colon\R^2\to\R$ be continuous, increasing in $t$ and Lipschitz in $x$. Must the partial derivative $f_x$ exist almost everywhere with respect to the measure $d\mu_g=d_tg(t,x)\,dx$?
We show that the answer is no, even when $f=g$. Our function $f$ is strictly increasing in $t$ and $1$-Lipschitz in $x$. At $\mu_f$-almost every point, its difference quotients in $x$ have $\limsup$ equal to $+1$ and $\liminf$ equal to $-1$, the most extreme values a $1$-Lipschitz function allows. We also explain why any counterexample must involve a badly behaved $g$: $f_x$ exists at $\mu_g$-almost every point where $g_x$ exists.
\end{abstract}

\section{Introduction}

Throughout, $f,g\colon\R^2\to\R$ are continuous, increasing in $t$, and Lipschitz in $x$.
The measure in question is
\[
  \mu_g(A)=\int_\R\int_\R \mathbf 1_A(t,x)\,d_tg(t,x)\,dx .
\]
Lowther asked whether $f_x=\partial f/\partial x$ must exist $\mu_g$-almost everywhere~\cite{lowther2011}.
The answer is negative.

\begin{theorem}\label{thm:main}
There is a continuous $f\colon\R^2\to\R$, strictly increasing in $t$ and $1$-Lipschitz in $x$, such that for $\mu_f$-almost every $(t,x)$,
\[
  \limsup_{h\to0}\frac{f(t,x+h)-f(t,x)}{h}=1,
  \qquad
  \liminf_{h\to0}\frac{f(t,x+h)-f(t,x)}{h}=-1 .
\]
In particular, $f_x$ exists only on a $\mu_f$-null set, and taking $g=f$ answers the question negatively.
\end{theorem}

\paragraph{Why the obvious argument fails.} For each fixed $t$, the function $f(t,\cdot)$ is Lipschitz, so it is differentiable at Lebesgue-almost every $x$.
One would like to integrate this over $t$ using Fubini's theorem.
But $\mu_g$ is not a product measure: its conditional measures $d_tg(\cdot,x)$ can be mutually singular for different values of $x$.
So a set can meet every line $\{t\}\times\R$ in a null set and still carry all of $\mu_g$.
The construction below makes this happen with the set where $f_x$ fails to exist.

\paragraph{The idea.} We define $f$ implicitly by
\[
  q(f+x)+q(f-x)=t,
\]
where $q$ is a continuous, strictly increasing, \emph{singular} function.
In the light-cone coordinates $u=f+x$ and $v=f-x$, three things happen:
\begin{itemize}[nosep]
  \item the graph of each $f(t,\cdot)$ becomes a level curve $q(u)+q(v)=t$;
  \item the measure $\mu_f$ becomes half of ordinary area;
  \item the slope of $f(t,\cdot)$ is read off from how far the level curve moves in $v$ compared with $u$.
\end{itemize}

\vspace{5mm}

Because $q$ is singular, how fast it grows near a typical point changes wildly from scale to scale.
At infinitely many scales, moving in $u$ is much ``cheaper'' than moving in $v$, which forces slope close to $+1$.
At infinitely many other scales the reverse happens, which forces slope close to $-1$.

\paragraph{Outline.} Section~\ref{sec:q} builds $q$ and Section~\ref{sec:f} builds $f$.
Section~\ref{sec:coords} sets up the light-cone coordinates.
Sections~\ref{sec:pin}--\ref{sec:proof} contain the heart of the argument.
Section~\ref{sec:g} proves the companion result about $g$.

\section{The building block $q$}\label{sec:q}

Let $\nu$ be the law of the random number $\sum_{j\ge1}d_j2^{-j}$, where the binary digits $d_j$ are independent with
\[
  \mathbb P(d_j=1)=\tfrac23,\qquad \mathbb P(d_j=0)=\tfrac13 .
\]
A \emph{dyadic interval of level $n$} is an interval $[k2^{-n},(k+1)2^{-n}]\subseteq[0,1]$.
Apart from its right endpoint, which has no mass, all its points share the same first $n$ binary digits $d_1,\dots,d_n$.
So its mass is
\begin{equation}\label{eq:mass}
  \nu(I)=\Big(\tfrac13\Big)^{n-s}\Big(\tfrac23\Big)^{s}=3^{-n}2^{s},
  \qquad s=d_1+\dots+d_n .
\end{equation}
In words: each digit $1$ doubles the mass compared with a digit $0$.
We will use two consequences repeatedly. If $I$ is a dyadic interval of level $m$, then
\begin{itemize}[nosep]
  \item its leftmost quarter (next two digits $00$) has mass $\tfrac19\,\nu(I)$;
  \item its right half (next digit $1$) has mass $\tfrac23\,\nu(I)$.
\end{itemize}

\begin{lemma}\label{lem:q}
The function $q_0(z)=\nu([0,z])$ is a continuous, strictly increasing bijection $[0,1]\to[0,1]$.
Hence the rule
\[
  q(z+m)=q_0(z)+m\qquad(z\in[0,1),\ m\in\Z)
\]
defines a continuous, strictly increasing bijection $q\colon\R\to\R$ with $q(z+m)=q(z)+m$ for all $z\in\R$ and $m\in\Z$.
\end{lemma}

\begin{proof}
Every point lies in a dyadic interval of level $n$, whose mass is at most $(2/3)^n\to0$.
So $\nu$ has no atoms, and $q_0$ is continuous.
Every nonempty open interval contains a dyadic interval, which has positive mass by~\eqref{eq:mass}.
So $q_0$ is strictly increasing.
Finally $q_0(0)=0$ and $q_0(1)=1$, so the translated copies fit together continuously.
\end{proof}

\section{The function $f$}\label{sec:f}

For each fixed $x$, the map $y\mapsto q(y+x)+q(y-x)$ is a continuous, strictly increasing bijection $\R\to\R$.
So there is exactly one function $f\colon\R^2\to\R$ with
\begin{equation}\label{eq:def}
  q\big(f(t,x)+x\big)+q\big(f(t,x)-x\big)=t\qquad\text{for all }(t,x)\in\R^2 .
\end{equation}

\begin{lemma}\label{lem:props}
The function $f$ is strictly increasing in $t$, $1$-Lipschitz in $x$, and jointly continuous.
\end{lemma}

\begin{proof}
For fixed $x$, the map $t\mapsto f(t,x)$ is the inverse of a continuous, strictly increasing bijection.
So it is continuous and strictly increasing.

For the Lipschitz bound, fix $t$ and write $y_i=f(t,x_i)$.
Suppose that $y_2-y_1>|x_2-x_1|$.
Then $y_2+x_2>y_1+x_1$ and $y_2-x_2>y_1-x_1$, so, since $q$ is strictly increasing,
\[
  t=q(y_2+x_2)+q(y_2-x_2)>q(y_1+x_1)+q(y_1-x_1)=t,
\]
which is absurd.
By symmetry, $|y_2-y_1|\le|x_2-x_1|$.

Joint continuity now follows from
\(
  |f(t',x')-f(t,x)|\le|x'-x|+|f(t',x)-f(t,x)| .\qedhere
\)
\end{proof}

\section{Light-cone coordinates}\label{sec:coords}

Write $\Leb$ for Lebesgue measure on $\R$ and $\Leb^2$ for Lebesgue measure on $\R^2$.
Define
\[
  \Theta(t,x)=\big(f(t,x)+x,\;f(t,x)-x\big)=:(u,v).
\]

\begin{lemma}[The measure becomes area]\label{lem:measure}
$\Theta$ is a homeomorphism of $\R^2$, with inverse $(u,v)\mapsto\big(q(u)+q(v),\tfrac{u-v}2\big)$.
For every Borel set $A\subseteq\R^2$,
\[
  \mu_f(A)=\tfrac12\,\Leb^2\big(\Theta(A)\big).
\]
\end{lemma}

\begin{proof}
Given $(u,v)$, put $t=q(u)+q(v)$, $x=\tfrac{u-v}2$ and $y=\tfrac{u+v}2$.
Then $q(y+x)+q(y-x)=t$, so $f(t,x)=y$ and $\Theta(t,x)=(u,v)$.
This shows that $\Theta$ is a bijection with the stated inverse, and both maps are continuous.

Now fix $x$ and let $\nu_x=d_tf(\cdot,x)$.
The map $t\mapsto f(t,x)$ is an increasing homeomorphism of $\R$, and $\nu_x((a,b])=f(b,x)-f(a,x)$.
So this map carries $\nu_x$ to Lebesgue measure.
For the $x$-section $A_x=\{t:(t,x)\in A\}$, this means $\nu_x(A_x)=\Leb\big(f(A_x,x)\big)$.
Integrating over $x$ gives
\[
  \mu_f(A)=\int_\R \Leb\big(f(A_x,x)\big)\,dx=\Leb^2\big(\{(x,f(t,x)):(t,x)\in A\}\big).
\]
Finally, the linear map $(x,y)\mapsto(y+x,y-x)$ has determinant of absolute value $2$, which accounts for the factor $\tfrac12$.
\end{proof}

So questions about ``$\mu_f$-almost every point'' become questions about ``almost every point of the plane'' in the $(u,v)$ coordinates.
Under $\Theta$, the graph of $f(t,\cdot)$ becomes the level curve
\[
  \Gamma_t=\{(u,v):q(u)+q(v)=t\}.
\]
The next lemma shows how to read slopes of $f$ off this curve.

\begin{lemma}[Slopes from the level curve]\label{lem:slope}
Let $(u_0,v_0)$ and $(u_1,v_1)$ be distinct points of $\Gamma_t$.
Put $\Delta u=u_1-u_0$, $\Delta v=v_1-v_0$ and $x_i=\frac{u_i-v_i}2$.
Then $\Delta u$ and $\Delta v$ are nonzero and of opposite signs, and $h=x_1-x_0$ satisfies $h\neq0$ and $|h|=\tfrac12(|\Delta u|+|\Delta v|)$.
Moreover
\[
  \frac{f(t,x_0+h)-f(t,x_0)}{h}=\frac{1-\rho}{1+\rho},
  \qquad
  \rho=\frac{|\Delta v|}{|\Delta u|}\in(0,\infty).
\]
\end{lemma}

\begin{proof}
On $\Gamma_t$ we have $q(u_1)-q(u_0)=-\big(q(v_1)-q(v_0)\big)$.
Since $q$ is strictly increasing, $\Delta u$ and $\Delta v$ vanish together and otherwise have opposite signs.
As the two points are distinct, both are nonzero.

Now $h=\tfrac12(\Delta u-\Delta v)$, and the change in $f$ is $\tfrac12(\Delta u+\Delta v)$.
If $\Delta u>0>\Delta v$, the quotient is $\frac{|\Delta u|-|\Delta v|}{|\Delta u|+|\Delta v|}=\frac{1-\rho}{1+\rho}$, and the case $\Delta u<0<\Delta v$ gives the same expression.
\end{proof}

The picture to keep in mind:
\begin{itemize}[nosep]
  \item slope close to $+1$ means $\rho\approx0$, so the level curve moves almost only in $u$;
  \item slope close to $-1$ means $\rho\approx\infty$, so it moves almost only in $v$.
\end{itemize}
To prove Theorem~\ref{thm:main}, we must show that at a typical point both situations occur at arbitrarily small scales.

\section{The pinning lemma}\label{sec:pin}

Take $u_0,v_0\in(0,1)$, neither of them a dyadic rational.
Write their binary digits as $u_0=\sum_j a_j2^{-j}$ and $v_0=\sum_j b_j2^{-j}$, and count the ones:
\[
  A_n=a_1+\dots+a_n,\qquad B_n=b_1+\dots+b_n,\qquad W_n=B_n-A_n .
\]
Let $I_n(u_0)$ and $I_n(v_0)$ be the dyadic intervals of level $n$ containing $u_0$ and $v_0$.
By~\eqref{eq:mass},
\[
  \nu(I_n(u_0))=3^{-n}2^{A_n},\qquad \nu(I_n(v_0))=3^{-n}2^{B_n}.
\]
So when $W_n$ is large, the $u$-interval is much lighter than the $v$-interval of the same length.
Recall also that $|q(u)-q(u')|=\nu([u,u'])$ for $u\le u'$ in $[0,1]$.

The next lemma is the key step.
It finds a point on the level curve through $(u_0,v_0)$ that is far away in $u$ but very close in $v$.

\begin{lemma}[Pinning]\label{lem:pin}
Let $k,n\ge1$ and $m=n+k$, and suppose that
\begin{enumerate}[label=\textup{(\roman*)},nosep]
  \item $W_n>(k+2)\log_23$, and
  \item $b_{m+1}=0$ and $b_{m+2}=1$.
\end{enumerate}
Let $u_1$ be the endpoint of $I_n(u_0)$ farther from $u_0$, and let $v_1$ be the unique point with $q(u_1)+q(v_1)=q(u_0)+q(v_0)$.
Then
\[
  |u_1-u_0|\ge2^{-n-1},\qquad |v_1-v_0|<2^{-m},
  \qquad\text{so}\qquad \frac{|v_1-v_0|}{|u_1-u_0|}<2^{1-k}.
\]
\end{lemma}

Condition (i) says the $u$-side is light at level $n$.
Condition (ii) says $v_0$ sits comfortably inside its level-$m$ interval, away from both ends, as in Figure~\ref{fig:quarter}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=11cm,y=1cm]
  \draw[thick] (0,0) -- (1,0);
  \foreach \p/\l in {0/{\gamma_m},0.25/{},0.5/{},1/{\delta_m}}
    \draw (\p,0.12) -- (\p,-0.12) node[below] {$\l$};
  \draw[decorate,decoration={brace,amplitude=5pt}] (0,0.25) -- (0.25,0.25)
    node[midway,above=5pt] {\small mass $\tfrac19\,\nu(I_m)$};
  \draw[decorate,decoration={brace,amplitude=5pt}] (0.5,0.25) -- (1,0.25)
    node[midway,above=5pt] {\small mass $\tfrac23\,\nu(I_m)$};
  \fill (0.37,0) circle (1.6pt) node[below=3pt] {$v_0$};
  \node at (0.375,0.55) {\small digits $01$};
\end{tikzpicture}
\caption{Condition (ii) places $v_0$ in the second quarter of $I_m(v_0)=[\gamma_m,\delta_m]$.
On each side of $v_0$ there is at least $\frac19\nu(I_m(v_0))$ of mass inside $I_m(v_0)$.}
\label{fig:quarter}
\end{figure}

\begin{proof}
\emph{The $u$-move is long but light.}
The interval $I_n(u_0)$ has length $2^{-n}$ and contains $u_0$, so its farther endpoint satisfies $|u_1-u_0|\ge2^{-n-1}$.
Both $u_0$ and $u_1$ lie in $I_n(u_0)$, so
\[
  |q(u_1)-q(u_0)|\le\nu(I_n(u_0))=3^{-n}2^{A_n}.
\]

\emph{Compare with the $v$-side.}
Since $B_m\ge B_n$, condition (i) gives $2^{B_m-A_n}\ge2^{W_n}>3^{k+2}$, that is,
\[
  3^{-n}2^{A_n}<3^{-(m+2)}2^{B_m}=\tfrac19\,\nu(I_m(v_0)).
\]
Since $(u_1,v_1)$ lies on the same level curve as $(u_0,v_0)$, this gives
\begin{equation}\label{eq:small}
  |q(v_1)-q(v_0)|=|q(u_1)-q(u_0)|<\tfrac19\,\nu(I_m(v_0)).
\end{equation}

\emph{The $v$-move is trapped.}
Write $I_m(v_0)=[\gamma_m,\delta_m]$.
By (ii) and Figure~\ref{fig:quarter},
\[
  q(v_0)-q(\gamma_m)\ge\tfrac19\,\nu(I_m(v_0)),
  \qquad
  q(\delta_m)-q(v_0)\ge\tfrac23\,\nu(I_m(v_0)).
\]
Together with~\eqref{eq:small}, this gives $q(\gamma_m)<q(v_1)<q(\delta_m)$.
Since $q$ is strictly increasing, $v_1$ lies strictly inside $I_m(v_0)$, so $|v_1-v_0|<2^{-m}=2^{-n-k}$.
Dividing by $|u_1-u_0|\ge2^{-n-1}$ gives the ratio bound.
\end{proof}

Exchanging the roles of $u$ and $v$ gives the mirror image.

\begin{lemma}[Pinning, mirrored]\label{lem:pin2}
Let $k,n\ge1$ and $m=n+k$, and suppose that
\begin{enumerate}[label=\textup{(\roman*$'$)},nosep]
  \item $-W_n>(k+2)\log_23$, and
  \item $a_{m+1}=0$ and $a_{m+2}=1$.
\end{enumerate}
Then there is a point $(u_1,v_1)\in\Gamma_{q(u_0)+q(v_0)}$ with
$|v_1-v_0|\ge2^{-n-1}$ and $|u_1-u_0|<2^{-m}$, so $\rho>2^{k-1}$.
\end{lemma}

\section{Typical points meet the conditions infinitely often}\label{sec:prob}

It remains to show that at almost every point, the conditions of the pinning lemmas hold at arbitrarily fine scales.
This is where probability enters: under Lebesgue measure, binary digits behave like fair coin flips.

\begin{lemma}\label{lem:prob}
For $\Leb^2$-almost every $(u_0,v_0)\in(0,1)^2$ the following holds.
For every $k\ge1$ and every $N$, there is some $n\ge N$ satisfying (i)--(ii), and some $n\ge N$ satisfying (i$'$)--(ii$'$).
\end{lemma}

\begin{proof}
Almost every point of $(0,1)^2$ has no dyadic rational coordinate.
Under $\Leb^2$, all the digits $a_j$ and $b_j$ are then independent fair coin flips.
Let $\mathcal F_n$ be the $\sigma$-algebra generated by the first $n$ digits of both coordinates.

\emph{Step 1: $W_n$ is unbounded in both directions.}
The process $W_n=\sum_{j\le n}(b_j-a_j)$ is a random walk on $\Z$.
Its steps are $\pm1$ with probability $\tfrac14$ each and $0$ with probability $\tfrac12$.
It has mean zero and finite variance, so it is recurrent and visits every integer infinitely often.
In particular, $\limsup_nW_n=+\infty$ and $\liminf_nW_n=-\infty$ almost surely.

\emph{Step 2: the digit pattern eventually appears.}
Fix $k$ and $N$, and put $C=(k+2)\log_23$.
We wait for $W_n$ to exceed $C$, then look at two digits a little later, and repeat.
Precisely, define the stopping times
\[
  \sigma_1=\inf\{n\ge N:W_n>C\},\qquad
  \sigma_{r+1}=\inf\{n\ge\sigma_r+k+2:W_n>C\}.
\]
By Step 1, they are all finite almost surely.
Consider the events
\[
  D_r=\{b_{\sigma_r+k+1}=0,\ b_{\sigma_r+k+2}=1\},
  \qquad
  E_r=D_1^c\cap\dots\cap D_r^c ,
\]
so $E_r$ says that the first $r$ attempts all failed.
The event $E_{r-1}$ depends only on digits up to time $\sigma_{r-1}+k+2\le\sigma_r$.
So $E_{r-1}\cap\{\sigma_r=n\}\in\mathcal F_n$.
The digits $b_{n+k+1},b_{n+k+2}$ are independent of $\mathcal F_n$ and equal $(0,1)$ with probability $\tfrac14$.
Summing over $n$,
\[
  \mathbb P(E_r)=\sum_{n\ge N}\mathbb P\big(E_{r-1}\cap\{\sigma_r=n\}\big)\cdot\tfrac34=\tfrac34\,\mathbb P(E_{r-1}).
\]
Hence $\mathbb P(E_r)=(3/4)^r\to0$.
So almost surely some attempt succeeds, and $n=\sigma_r\ge N$ satisfies (i)--(ii).

The mirrored statement follows by exchanging the two coordinates.
Intersecting over the countably many pairs $(k,N)$ finishes the proof.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $G\subseteq(0,1)^2$ be the full-measure set given by Lemma~\ref{lem:prob}.
Write $\{z\}$ for the fractional part of $z$, and let
\[
  \widetilde G=\{(u,v)\in\R^2:\ u,v\notin\Z,\ (\{u\},\{v\})\in G\}.
\]
This set has full $\Leb^2$-measure in $\R^2$.
Since $q(z+m)=q(z)+m$, translating $(u,v)$ by an integer vector shifts $q(u)+q(v)$ by a constant.
So it maps level curves to level curves and preserves the increments $\Delta u$ and $\Delta v$.
Lemmas~\ref{lem:pin} and~\ref{lem:pin2} therefore apply at every point of $\widetilde G$, after translating to the unit square. Fix $(u_0,v_0)\in\widetilde G$, and let $(t_0,x_0)=\Theta^{-1}(u_0,v_0)$.

\emph{Slopes close to $+1$.}
For each $k\ge1$, Lemma~\ref{lem:prob} gives $n\ge k$ satisfying (i)--(ii).
Lemma~\ref{lem:pin} then gives a point of $\Gamma_{t_0}$ with $\rho_k<2^{1-k}$.
By Lemma~\ref{lem:slope}, this point corresponds to a step $h_k\neq0$ with $|h_k|\le2^{-n}\le2^{-k}$, and
\[
  \frac{f(t_0,x_0+h_k)-f(t_0,x_0)}{h_k}=\frac{1-\rho_k}{1+\rho_k}\xrightarrow[k\to\infty]{}1 .
\]

\emph{Slopes close to $-1$.}
In the same way, Lemma~\ref{lem:pin2} gives steps $h'_k\to0$ along which $\rho\to\infty$, so the quotients tend to $-1$.

\emph{Conclusion.}
Every difference quotient lies in $[-1,1]$ because $f$ is $1$-Lipschitz in $x$.
So at every point of $\Theta^{-1}(\widetilde G)$ the $\limsup$ is exactly $1$ and the $\liminf$ is exactly $-1$.
Let $N$ be the set of $(t,x)$ where $f_x$ exists.
Because $f$ is continuous, the $\limsup$ and $\liminf$ can be computed over rational $h$, so $N$ is Borel.
We have shown $\Theta(N)\subseteq\R^2\setminus\widetilde G$, which is a null set.
By Lemma~\ref{lem:measure}, $\mu_f(N)=\tfrac12\Leb^2(\Theta(N))=0$.
\qed

\section{The role of $g$}\label{sec:g}

Taking $g=f$ in Theorem~\ref{thm:main} is not just convenient.
The next result shows that a counterexample is impossible unless $g$ itself fails to be differentiable in $x$ on a set of positive $\mu_g$-measure.

\begin{proposition}\label{prop:g}
Let $f,g\colon\R^2\to\R$ be continuous, increasing in $t$, and locally uniformly Lipschitz in $x$.
Then $f_x$ exists at $\mu_g$-almost every point where $g_x$ exists; that is,
\[
  \mu_g\big(\{(t,x):f_x(t,x)\text{ does not exist, but }g_x(t,x)\text{ exists}\}\big)=0 .
\]
In particular, if $g$ is differentiable in $x$, then $f_x$ exists $\mu_g$-almost everywhere.
\end{proposition}

\paragraph{Idea of the proof.}
We change coordinates so that $\mu_g$ becomes area, just as in Section~\ref{sec:coords}, but now using $g$-values $u=g(t,x)$ in place of $t$.
In these coordinates $f$ becomes a function $F(u,x)$ that is monotone along a cone of directions, and such functions are differentiable almost everywhere.
Finally, a squeeze argument shows that the $x$-increment of $f$ is, to first order, $F_u$ times the $x$-increment of $g$ plus $F_x$ times the step.
So $f_x$ exists wherever $g_x$ does.

\begin{proof}
\emph{Localising.}
Cover $\R^2$ by countably many bounded open rectangles.
It is enough to work on one of them, $R=(a,b)\times(c,d)$, on which $f$ and $g$ are Lipschitz in $x$ with constants $L_f$ and $L_g$.
Enlarging $L_g$ if necessary, we may assume $L_g\ge1$, so that we can divide by it.
By continuity, the Lipschitz bounds also hold at $t=a$ and $t=b$.

\emph{The change of variables.}
Let
\[
  U=\{(u,x):\ c<x<d,\ g(a,x)<u<g(b,x)\},
\]
which is open because $g$ is continuous.
For $(u,x)\in U$, define the right-continuous inverse
\[
  \tau(u,x)=\sup\{s\in(a,b):g(s,x)\le u\}\in(a,b).
\]
Since $g(\cdot,x)$ is continuous, $g(\tau(u,x),x)=u$.
For each fixed $x$, the map $u\mapsto\tau(u,x)$ carries Lebesgue measure on $(g(a,x),g(b,x))$ to $d_tg(\cdot,x)$ on $(a,b)$.
So $\Psi(u,x)=(\tau(u,x),x)$ carries $\Leb^2|_U$ to $\mu_g|_R$.
Consequently, a Borel set is $\mu_g$-null in $R$ as soon as its preimage under $\Psi$ is $\Leb^2$-null in $U$.

\emph{Step 1: $F(u,x):=f(\tau(u,x),x)$ is differentiable at almost every point of $U$.}
Since $\tau$ and $f$ are increasing in their first arguments, $F$ is increasing in $u$.

Next take $(u,x)\in U$ and $x'\in(c,d)$, put $\delta=|x'-x|$, and suppose $(u+L_g\delta,x')\in U$. Write $t=\tau(u,x)$. Then $g(t,x')\le g(t,x)+L_g\delta=u+L_g\delta$, so $\tau(u+L_g\delta,x')\ge t$. Since $f$ is increasing in $t$ and $L_f$-Lipschitz in $x$,
\[
  F(u+L_g\delta,x')=f\big(\tau(u+L_g\delta,x'),x'\big)\ge f(t,x')\ge f(t,x)-L_f\delta=F(u,x)-L_f\delta .
\]
Put $H(u,x)=F(u,x)+\tfrac{L_f}{L_g}u$.
The inequality above says exactly that $H(u+L_g\delta,x')\ge H(u,x)$.

Now let $K=\{(c_1,c_2):c_1\ge L_g|c_2|\}$, a cone with nonempty interior. We claim that $H(p+c)\ge H(p)$ whenever $p$ and $p+c$ lie in $U$ and $c\in K$. Write $p=(u,x)$ and $c=(c_1,c_2)$, and consider the intermediate point $p'=(u+L_g|c_2|,\,x+c_2)$.
It lies in $U$: on one side $u+L_g|c_2|\le u+c_1<g(b,x+c_2)$, and on the other side $g(a,x+c_2)\le g(a,x)+L_g|c_2|<u+L_g|c_2|$.
So $H(p)\le H(p')$ by the previous paragraph.
Also $H(p')\le H(p+c)$, because $H$ is increasing in $u$ and the slice of $U$ at height $x+c_2$ is an interval.

Choose two linearly independent vectors in the interior of $K$ and use them as coordinate axes.
In these coordinates, $H$ is increasing in each variable separately on every small box inside $U$.
By the theorem of Chabrillac and Crouzeix~\cite{chabrillac-crouzeix1987}, a function increasing in each variable is differentiable almost everywhere.
Hence $H$, and therefore $F$, is Fr\'echet differentiable at $\Leb^2$-almost every point of $U$.

\emph{Step 2: pulling differentiability back to $f$.}
Suppose $F$ is Fr\'echet differentiable at $(u,x)\in U$, with partial derivatives $F_u$ and $F_x$, and let $t=\tau(u,x)$.
For $x'$ close to $x$, set
\[
  u'=g(t,x')\qquad\text{and}\qquad v=u'-(x'-x)^2<u' .
\]
For $x'$ close enough to $x$, both $(u',x')$ and $(v,x')$ lie in $U$.
Moreover $|u'-u|\le L_g|x'-x|$, because $u=g(t,x)$.

The set $\{s\in(a,b):g(s,x')=u'\}$ is a closed interval containing $t$, and its right endpoint is $\tau(u',x')$.
Any $s$ with $g(s,x')\le v<u'$ must lie to the left of $t$, so $\tau(v,x')\le t\le\tau(u',x')$.
Because $f$ is increasing in $t$, this squeezes $f(t,x')$:
\[
  F(v,x')\le f(t,x')\le F(u',x').
\]
Since $v-u'=-(x'-x)^2=o(|x'-x|)$, differentiability of $F$ at $(u,x)$ shows that both ends of the squeeze equal
\[
  F(u,x)+F_u\,(u'-u)+F_x\,(x'-x)+o(|x'-x|).
\]
Using $F(u,x)=f(t,x)$ and $u'-u=g(t,x')-g(t,x)$, we obtain
\[
  f(t,x')-f(t,x)=F_u\big(g(t,x')-g(t,x)\big)+F_x\,(x'-x)+o(|x'-x|).
\]
Divide by $x'-x$ and let $x'\to x$.
If $g_x(t,x)$ exists, then $f_x(t,x)$ exists and equals $F_u\,g_x(t,x)+F_x$.

\emph{Conclusion.}
Let $B$ be the Borel set of points of $R$ where $g_x$ exists but $f_x$ does not.
By Step 2, $\Psi^{-1}(B)$ is contained in the set where $F$ is not differentiable, which is $\Leb^2$-null by Step 1.
So $\mu_g(B)=0$.
\end{proof}

\section{Remarks}

\begin{enumerate}[leftmargin=*]
  \item \textbf{Other biases.}
  The weights $\tfrac13,\tfrac23$ are chosen purely to make the computations cleaner. Any Bernoulli bias $p\ne\tfrac12$ works with the same proof, after adjusting the constant in Lemma~\ref{lem:pin}(i).

  \item \textbf{A second positive case.}
  Besides Proposition~\ref{prop:g}, the answer to Lowther's question is also yes when all the measures $d_tg(\cdot,x)$ are absolutely continuous with respect to one fixed $\sigma$-finite measure on the $t$-line.
  This follows directly from Fubini's theorem.

  \item \textbf{The geometric picture.}
  Each level curve $\Gamma_t$ is the graph of a monotone function, so it has a tangent at almost every point \emph{along the curve}.
  The bad points form a null set on every single curve, yet they fill almost all of the plane.
  This is a ``Fubini foiled'' phenomenon: the foliation of the plane by the curves $\Gamma_t$ is not absolutely continuous.
\end{enumerate}

\section*{Provenance and AI disclosure}

The mathematics in this note was generated by AI systems. The author's role was to prompt the systems, compare their answers, and assemble this note.

\paragraph{Priority.} This note was motivated by a reply from Maximilian Janisch on X, reporting that Astra~6.3~Ultra had solved MathOverflow question~77957~\cite{lowther2011}. Its solution uses a different, iterative construction, in which the difference quotients tend to $\pm\tfrac12$ along suitable sequences.

\paragraph{Theorem~\ref{thm:main}.}
The counterexample and the proof presented here were generated by Neon (High), without reference to Astra's solution. This happened after some initial failed attempts, and after Neon was prompted with the news that Astra~6.3~Ultra had solved the problem. Independently, and also without access to Astra's solution or online references, Claude Opus~5.5 (High) found the same construction, $q(f+x)+q(f-x)=t$ with $q$ the distribution function of a biased Bernoulli measure. Its proof went through the law of the iterated logarithm instead of the pinning lemma. However, we have chosen to present Neon's argument because it is cleaner.

\paragraph{Proposition~\ref{prop:g}.} The statement and the strategy of its proof (the change of variables, cone-monotonicity, and the squeeze in Step~2) were proposed by Claude Opus~5.5.

\paragraph{Exposition.} This note was written and edited with the help of Claude Opus~5.5.

\paragraph{Responsibility.} The author takes full responsibility for the contents of this note, including any errors.

\end{document}